\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.30in,textheight=9.00in,centering,headsep=15pt,footskip=22pt]{geometry}
\usepackage{amssymb,mathtools}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={A stretched exponential bound for regular increasing three-wise intersecting families},pdfauthor={Chengxi Yang}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\Inf}{\operatorname{Inf}}
\newcommand{\wh}{\widehat}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\com}{\setminus}

\renewcommand{\emptyset}{\varnothing}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\begin{document}
\title[Regular increasing three-wise intersecting families]{A stretched exponential bound for regular\\increasing three-wise intersecting families}
\author{Chengxi Yang}
\address{University of Science and Technology of China, Hefei, China}
\date{}
\begin{abstract}
Let $\A\subseteq 2^{[n]}$ be increasing and three-wise intersecting, with density $\alpha>0$.
We prove that for every $\eps>0$ some point belongs to at least
$\tfrac12(1+c_\eps(\log(e/\alpha))^{-14-\eps})|\A|$ members of $\A$, where $c_\eps>0$ depends only on $\eps$.
If $\A$ is regular, the same lower bound holds at every point. Subadditivity of entropy then gives
$|\A|\le 2^n\exp(-c_\delta n^\delta)$ for every fixed $0<\delta<1/29$, with $c_\delta>0$ depending only on $\delta$.
This answers a question of Frankston, Kahn and Narayanan.
Passing to the upward closure gives the same bound for all symmetric three-wise intersecting families, proving the revised conjecture of Ellis and Narayanan.
\end{abstract}
\maketitle

\section{Introduction}

Let $n$ be a positive integer. When $n$ is odd, the subsets of $[n]=\{1,\ldots,n\}$ of size greater than $n/2$ form an intersecting family of size $2^{n-1}$.
All points play the same role in this example.
How large can such a family be if we require every \emph{three} members to have a common point?

A family $\A\subseteq 2^{[n]}$ is \emph{three-wise intersecting} if
$A\cap B\cap C\ne\emptyset$ for all $A,B,C\in\A$, with repetitions allowed.
We call $\A$ \emph{symmetric} if, for every $i,j\in[n]$, some permutation of $[n]$ preserving $\A$ sends $i$ to $j$.
In particular, a symmetric family is \emph{regular}, meaning that all points belong to the same number of members.
We call $\A$ \emph{increasing} if every superset in $[n]$ of a member of $\A$ also belongs to $\A$.

Ellis and Narayanan \cite[Theorem~1.2]{EN} proved a conjecture of Frankl by showing that a symmetric three-wise intersecting family has density
$\alpha=|\A|/2^n\le n^{-c}$ for some absolute $c>0$.
In the revised form of their conjecture \cite[Conjecture~3.1, version~5]{EN}, they ask whether $\alpha\le\exp(-c n^\delta)$ for some absolute $c,\delta>0$. See also \cite[Conjecture~6.4]{E}.

Regularity alone permits much denser examples.
Frankl constructed regular three-wise intersecting families of density bounded away from zero, as recorded in \cite[p.~2]{FKN}.
For regular increasing three-wise intersecting families, Frankston, Kahn and Narayanan \cite[Theorem~1.2 and Section~4]{FKN} proved that $\alpha=o(1)$ and asked whether the same stretched exponential bound holds.
Chang \cite[Theorem~1.1]{Ch} proved that $\alpha\le\sqrt{W(n)/n}$, where $W(n)e^{W(n)}=n$. In particular, $\alpha\le\sqrt{(\log n)/n}$ for $n\ge3$.
All logarithms are natural unless otherwise indicated.

\begin{thm}\label{main}
For every $0<\delta<1/29$ there exists $c_\delta>0$ such that every regular increasing three-wise intersecting family $\A\subseteq 2^{[n]}$ satisfies
\[
           |\A|\le 2^n\exp(-c_\delta n^\delta).
\]
The same bound holds for every symmetric three-wise intersecting family.
\end{thm}

To deduce the second assertion, take the upward closure of a symmetric three-wise intersecting family.
It is still symmetric, hence regular, and it is three-wise intersecting since each of its members contains a member of the original family.

A construction of Riordan \cite[Section~3]{EN} shows that one cannot take $\delta>1/2$.
For odd $k$, partition $[k^2]$ into $k$ blocks of size $k$. Take all sets that contain a majority of each block and at least one entire block.
The family is symmetric and increasing. Given three such sets, choose a block contained in the first. The other two contain intersecting majorities of this block.
A uniform random subset of $[k^2]$ contains a majority of every block with probability $2^{-k}$. Conditional on this event, its intersections with the blocks remain independent, and each block is full with probability $2^{1-k}$.
The density is therefore $2^{-k}[1-(1-2^{1-k})^k]=2^{-2k+o(k)}$.

\subsection{A point of large degree}
Let $\A$ be a nonempty family of density $\alpha$, and choose $A$ uniformly from $\A$. Put
\[
 b_i=2\PP(i\in A)-1,\qquad b=\max_{i\in[n]}b_i,\qquad D=\log(e/\alpha).
\]
The biases $b_i$ are nonnegative when $\A$ is increasing and equal when $\A$ is regular.
The entropy of $A$ gives
\begin{equation}\label{eq:entropy}
                  \frac12\sum_{i=1}^n b_i^2\le\log(1/\alpha).
\end{equation}
Indeed, let $h(t)=-t\log t-(1-t)\log(1-t)$, with $0\log0=0$. By subadditivity of entropy,
$\log|\A|\le\sum_i h((1+b_i)/2)$, as in \cite[Claim~3.2]{FKN}.
Now $h((1+u)/2)\le\log 2-u^2/2$ by $h''\le-4$ and continuity.

For a regular increasing family, \eqref{eq:entropy} reads $nb^2/2\le D-1$.
Thus a lower bound $b\ge cD^{-\gamma}$ gives $n=O(D^{2\gamma+1})$.
We prove the bias bound for all increasing three-wise intersecting families.

\begin{thm}\label{bias}
For every $\eps>0$ there is a constant $c_\eps>0$ such that every nonempty increasing three-wise intersecting family satisfies
\[
                       b\ge c_\eps D^{-14-\eps}.
\]
\end{thm}

With $\gamma=14+\eps$ we have $2\gamma+1=29+2\eps$, which explains the range $0<\delta<1/29$ in Theorem~\ref{main}.
More generally, we can replace $n$ by the number of points whose bias is at least half the maximum.

\begin{cor}\label{spread}
Let $\A$ be as in Theorem~\ref{bias} and let $m=|\{i:b_i\ge b/2\}|$.
For every $0<\delta<1/29$ there is a constant $c_\delta>0$ such that $\alpha\le\exp(-c_\delta m^\delta)$.
\end{cor}

\begin{proof}
By \eqref{eq:entropy}, $mb^2/8\le D-1$, so Theorem~\ref{bias} gives
$m\le 8c_\eps^{-2} D^{29+2\eps}$.
Take $\eps=(1/\delta-29)/2$. Since $\A$ contains at most one set from each complementary pair, $\alpha\le1/2$ and hence $D\le(1+1/\log 2)\log(1/\alpha)$.
\end{proof}

For a nonempty regular increasing family $m=n$, so Corollary~\ref{spread} proves the first assertion of Theorem~\ref{main}. The empty family satisfies the bound trivially.

\subsection{Idea of the proof}
Identify sets with their indicator vectors. The vectors $x,y,x+y$ in $\F_2^n$ have no common $1$, so they cannot all belong to $\A$.
As in Chang's argument \cite[Section~1]{Ch}, it follows that the sum of the cubes of the Fourier coefficients of $\one_\A$ is zero.
For an increasing family the singleton coefficients have absolute values $\alpha b_i$, and every nonconstant coefficient has absolute value at most $\alpha b$ (see \eqref{eq:coefficient}).
The constant coefficient is $\alpha$. Bounding one factor in each of the other terms by $\alpha b$ and summing the remaining squares gives $\alpha^3\le\alpha b(\alpha-\alpha^2)$, or $b\ge\alpha/(1-\alpha)$.
For small $\alpha$ this falls far short of Theorem~\ref{bias}.

This estimate treats every nonconstant coefficient as if it could be as large as $\alpha b$.
How much of the total sum of squares, $\alpha$, can just $M$ frequencies carry?
Suppose for the moment that the sum of the $M$ largest squared coefficients were at most $C\alpha^2M^\theta$ for all $M$, with $C$ and $\theta<1/3$ independent of the family.
The $M$th largest absolute coefficient would then be at most $\sqrt C\,\alpha M^{-(1-\theta)/2}$.
Since $3(1-\theta)/2>1$, the absolute cubes beyond a bounded number of terms would sum to less than $\alpha^3/2$.
For $b$ sufficiently small, the remaining nonconstant terms could not supply the other half.

For low degrees we can prove such a bound provided that fixing a few coordinates increases the density by at most a constant factor.
Indeed, suppose the $M$ frequencies are all contained in a small block $U$.
Averaging $\one_\A$ outside $U$ preserves their coefficients and gives a function of mean $\alpha$ bounded by $O(\alpha)$. By Parseval the sum of these $M$ squared coefficients is $O(\alpha^2)$.
In general, each frequency contains a small subset that we use to specify a block covering that frequency. The difficulty is to estimate the contributions of all these subsets together.

To arrange this local density bound, we would like to pass to a denser section whenever fixing a small block to all ones doubles the density.
But discarding the block may remove every common point of three members.
We therefore fix it in just one of three copies of the family, leaving enough freedom in the other two to choose complementary strings on the block. Any common point of the completed sets must then lie outside it.

The estimate for low degrees leaves the high-degree terms in the cubic sum uncontrolled.
To damp their contribution, we modify the rule $z=x+y$. Independently at each coordinate we use $z_i=1-x_i$ with a small probability and $z_i=x_i+y_i$ otherwise.
Both choices exclude a common $1$. Averaging over the two choices produces the decay at high degrees.
In the Fourier sum two frequencies still agree, while the third is obtained from their common value by random deletion. Our low-degree estimate must allow for this deletion.

\section{Two lemmas on the discrete cube}\label{sec:lemmas}

All expectations on a finite cube $\{0,1\}^V$ use the uniform measure unless specified otherwise.
For a real function $g$ put $\|g\|_r=(\E|g|^r)^{1/r}$ for $1\le r<\infty$.
For $S\subseteq V$ write $\chi_S(x)=(-1)^{\sum_{i\in S}x_i}$. The characters form an orthonormal basis, so that
\[
 \wh g(S)=\E[g\chi_S],\qquad
 g=\sum_{S\subseteq V}\wh g(S)\chi_S,\qquad
 \sum_{S\subseteq V}\wh g(S)^2=\|g\|_2^2.
\]
For a Boolean function $g\colon\{0,1\}^V\to\{0,1\}$, write $\mu_g=\E g$ and
$\Inf_i(g)=\PP(g(x)\ne g(x^{(i)}))$, where $x^{(i)}$ is obtained by flipping bit $i$.
For increasing $g$ of positive mean, put $b(g)=\max_i\Inf_i(g)/(2\mu_g)$, with value zero if $V$ is empty.
Writing $g_0,g_1$ for the sections obtained by fixing $x_i$ to $0,1$, respectively, we have $\Inf_i(g)=\E(g_1-g_0)$ and
\begin{equation}\label{eq:coefficient}
 \wh g(\{i\})=-\tfrac12\Inf_i(g),\qquad
 |\wh g(S)|=\tfrac12\big|\E[(g_1-g_0)\chi_{S\com\{i\}}]\big|
 \le \tfrac12\Inf_i(g)\quad(i\in S).
\end{equation}
In particular $b(\one_\A)=b$, since $\wh{\one_\A}(\{i\})=-\alpha b_i$.
Fixing $x_i=1$ multiplies the mean by $1+\Inf_i(g)/(2\mu_g)$.

Thus the parameter $m$ in Corollary~\ref{spread} counts first-level coefficients whose absolute value is at least half the maximum on that level.
For the uniform measure, Keller, Lifshitz and Marcus \cite[Section~1.4]{KLM} use $1/\sqrt2$ in place of $1/2$ in their definition.

We shall use the following form of the Bonami--Beckner inequality on the uniform cube. For real $g$ and $0\le u\le1$,
\begin{equation}\label{eq:hc}
                \sum_S u^{|S|}\wh g(S)^2\le\|g\|_{1+u}^2.
\end{equation}
Indeed, the noise operator with multiplier $u^{|S|/2}$ is self-adjoint.
For $u>0$, apply duality to the bound from $L^2$ to $L^{1+1/u}$ in \cite[Theorem~1]{KLM} and square the resulting inequality.
For $u=0$ we use $|\E g|\le\|g\|_1$. We take $0^0=1$ throughout.

We now turn to Theorem~\ref{bias}. Write $\eps=4\sigma$ and fix $\sigma>0$.
It suffices to consider $D$ sufficiently large in terms of $\sigma$.
Indeed, for independent uniform $X,Y$ and $f=\one_\A$, three-wise intersection and orthogonality give
\[
 0=\E[f(X)f(Y)f(X+Y)]=\sum_S\wh f(S)^3 .
\]
Here $+$ is addition modulo two in each coordinate.
The equality on the right follows from $\chi_S(X+Y)=\chi_S(X)\chi_S(Y)$. The term at the empty set is $\alpha^3$. By \eqref{eq:coefficient} and Parseval,
\[
  \alpha^3\le \max_{S\ne\emptyset}|\wh f(S)|\sum_{S\ne\emptyset}\wh f(S)^2
             \le \alpha b(\alpha-\alpha^2).
\]
This proves the bound $b\ge\alpha/(1-\alpha)$ used in the introduction. For bounded $D$ it yields Theorem~\ref{bias} on taking $c_\eps$ sufficiently small.

Suppose for a contradiction that
\begin{equation}\label{eq:small}
                         b\le D^{-14-4\sigma}.
\end{equation}
Our first lemma gives local control of the density in three families while preserving the intersection condition across them.
We call $F_1,F_2,F_3$ \emph{three-wise cross-intersecting} if $F_1(x)F_2(y)F_3(z)=1$ implies that $x,y,z$ have a common $1$.
Set $K=\lfloor D^{11+\sigma}\rfloor$. This choice will give the limiting exponent $3/(9+\sigma)<1/3$ in Section~\ref{sec:spectrum}.

\begin{lem}\label{sections}
For $D$ sufficiently large in terms of $\sigma$, assumption \eqref{eq:small} implies that there exist increasing Boolean functions $F_1,F_2,F_3$ on a common cube $\{0,1\}^V$ that are three-wise cross-intersecting and have means $\mu_j\ge\alpha/2$.
Each $v=F_j$ satisfies
\begin{equation}\label{eq:local}
 \E[v\mid x_I=a]\le 3\E v
 \qquad(I\subseteq V,\ |I|\le K,\ a\in\{0,1\}^I).
\end{equation}
In addition, $b(F_3)\le D^{-1}$.
\end{lem}

The second lemma converts the local density bound \eqref{eq:local} into a bound on Fourier mass.
For $S\subseteq V$ let $R_q(S)$ be obtained by deleting each element of $S$ independently with probability $q$.
We need the estimate both without deletion and with deletion probability $p=1/(100D)$.
We take $d=\lceil1000D^2\rceil$ so that $pd\ge10D$, which will give sufficient decay above degree $d$.

\begin{lem}\label{spectral}
There are an absolute $C$ and a number $0<\theta=\theta(\sigma)<1/3$ with the following property for all sufficiently large $D$ in terms of $\sigma$.
Let $v$ be a Boolean function of mean $\mu\ge\alpha/2$ satisfying \eqref{eq:local}.
If $\B$ consists of $M\ge1$ distinct subsets of $V$ of size at most $d$, then for $q\in\{0,p\}$,
\begin{equation}\label{eq:spectral}
 \sum_{|S|\le d}\wh v(S)^2\,\PP(R_q(S)\in\B)\le C\mu^2 M^\theta .
\end{equation}
\end{lem}

In Section~\ref{sec:joint} we use \eqref{eq:spectral} in two ways. With $q=0$ we count the large coefficients of $F_3$. With $q=p$ we bound the Fourier mass of $F_1$ and $F_2$, weighting each frequency by the probability that deletion takes it into this collection. Only $F_3$ needs a separate bound on its largest nonconstant coefficient.
We prove Lemmas~\ref{sections} and~\ref{spectral} in Sections~\ref{sec:section} and~\ref{sec:spectrum}, respectively.

\section{A distribution on triples with empty intersection}\label{sec:joint}

Let $F_1,F_2,F_3$ be as in Lemma~\ref{sections}, and take independent uniform vectors $X,Y$ on $\{0,1\}^V$.
Independently across coordinates and independently of $X,Y$, choose between the two rules
\[
 Z_i=
 \begin{cases}
  X_i+Y_i\pmod 2 &\text{with probability }1-p,\\
  1-X_i &\text{with probability }p .
 \end{cases}
\]
Neither rule allows $X_i=Z_i=Y_i=1$. Thus $\E[F_1(X)F_2(Z)F_3(Y)]=0$ by three-wise cross-intersection.

Both rules contribute a factor $\chi_{\{i\}}(X)$ to $\chi_{\{i\}}(Z)$. The other factor is $\chi_{\{i\}}(Y)$ under the first rule and $-1$ under the second.
Averaging over the choice of rule gives
$\E[\chi_S(Z)\mid X,Y]=\chi_S(X)\prod_{i\in S}((1-p)\chi_{\{i\}}(Y)-p)$.
Expanding $F_2(Z)$ and averaging first over $X$, we obtain
\begin{align}
 0&=\sum_{S\subseteq V}\wh F_1(S)\wh F_2(S) Q(S),\label{eq:identity}\\
 Q(S)&=\E_Y\bigg[F_3(Y)\prod_{i\in S}\big((1-p)\chi_{\{i\}}(Y)-p\big)\bigg]\notag\\
 &=\E_R\big[(-1)^{|S\com R|}\wh F_3(R)\big],\qquad R=R_p(S).
 \label{eq:q}
\end{align}
The term $S=\emptyset$ in \eqref{eq:identity} is $P=\mu_1\mu_2\mu_3$.
At high degrees the product in \eqref{eq:q} gives exponential decay. At low degrees we use the second expression for $Q(S)$ and distinguish whether the random set $R$ is empty.

\subsection{High degrees}
After averaging over the two rules, the factor corresponding to $i$ has absolute value $1-2p$ when $Y_i=0$ and $1$ when $Y_i=1$. Its mean absolute value is $1-p$.
Since $0\le F_3\le1$, independence of the bits of $Y$ gives $|Q(S)|\le(1-p)^{|S|}$.
By Cauchy--Schwarz and Parseval the contribution from $|S|>d$ has absolute value at most
\[
 e^{-pd}\sqrt{\mu_1\mu_2}\le e^{-8D}P,
\]
where we used $pd\ge10D$ and $\sqrt{\mu_1\mu_2}/P=1/(\mu_3\sqrt{\mu_1\mu_2})\le e^{2D}$, since $\log(1/\mu_j)\le D$.

\subsection{Low degrees with all coordinates deleted}
For $1\le|S|\le d$ the event $R=\emptyset$ in \eqref{eq:q} has probability $p^{|S|}$.
By Cauchy--Schwarz, the absolute value of the total contribution from this event is at most
\[
 \mu_3\prod_{j=1}^2\left(\sum_{S\ne\emptyset}p^{|S|}\wh F_j(S)^2\right)^{1/2}
 \le (e^{1/50}-1)P.
\]
Indeed, by \eqref{eq:hc} each sum is at most
$\mu_j^{2/(1+p)}-\mu_j^2\le(e^{2pD}-1)\mu_j^2$.
Thus the choice $pD=1/100$ keeps this contribution small.

\subsection{Low degrees with a nonempty remainder}
We group the nonzero Fourier coefficients of $F_3$ according to their size relative to $\mu_3$.
For $\zeta=2^{-\ell}$ with $\ell=0,1,\ldots$, put
\[
 \B_\zeta=\{R:1\le|R|\le d,\ \zeta\mu_3/2<|\wh F_3(R)|\le\zeta\mu_3\},
 \qquad M_\zeta=|\B_\zeta|.
\]
By \eqref{eq:coefficient} and Lemma~\ref{sections}, a nonempty class has $\zeta\le2/D$.
For each such class apply Lemma~\ref{spectral} to $F_3$ with $q=0$. Since $R_0(S)=S$, we obtain
\begin{equation}\label{eq:number}
 M_\zeta \zeta^2\mu_3^2/4\le C\mu_3^2M_\zeta^\theta,
 \qquad M_\zeta\le(4C/\zeta^2)^{1/(1-\theta)}.
\end{equation}
Parseval alone would give only $M_\zeta\le 4/(\zeta^2\mu_3)$. The absence of $1/\mu_3$ in \eqref{eq:number} is essential, since $\mu_3$ may be exponentially small in $D$.

A frequency $S$ in \eqref{eq:identity} can contribute to this class even if $S\notin\B_\zeta$.
Its weight is $w_\zeta(S)=\PP(R_p(S)\in\B_\zeta)$.
Applying Cauchy--Schwarz with this weight and then Lemma~\ref{spectral} with $q=p$, we bound the absolute contribution of the class by
\begin{align*}
 &\zeta\mu_3\sum_{1\le|S|\le d}
       |\wh F_1(S)\wh F_2(S)|w_\zeta(S)\\
 &\quad\le \zeta\mu_3\prod_{j=1}^2
     \left(\sum_{|S|\le d}\wh F_j(S)^2w_\zeta(S)\right)^{1/2}\\
 &\quad\le CP\zeta M_\zeta^\theta
 \le C_\sigma P\zeta^\eta,\qquad \eta=\frac{1-3\theta}{1-\theta}>0,
\end{align*}
where the last step uses \eqref{eq:number}.
Summing the geometric series over $\zeta\le2/D$, including the first two contributions and dividing \eqref{eq:identity} by $P$, we obtain
\[
 1\le e^{-8D}+e^{1/50}-1+
        C_\sigma\frac{(2/D)^\eta}{1-2^{-\eta}}.
\]
For fixed $\sigma$ the right-hand side tends to $e^{1/50}-1<1$ as $D\to\infty$.
This contradiction proves Theorem~\ref{bias} subject to the two lemmas.

\section{Three families on the same coordinates}\label{sec:section}

We prove Lemma~\ref{sections}. When we fix a block of coordinates to $1$ in one copy, we need complementary completions on that block in the other two.
To leave room for this choice, we retain only fibres on which a large proportion of completions succeed.

\subsection{Removing coordinates}
Let $g$ be an increasing Boolean function of positive mean and let $U$ be a set of its coordinates.
For each assignment $y$ outside $U$, the completions of $y$ on $U$ form a fibre. Write
\[
 P_U g=\E_{x_U}g,\qquad B_U g=\one_{\{P_U g>7/8\}}.
\]
Both functions are increasing and depend only on the coordinates outside $U$.
If $B_Ug(y)=1$, a uniform completion of $y$ on $U$ makes $g=1$ with probability greater than $7/8$.
We first bound the loss in density when we replace $g$ by $B_Ug$.

For $a\in[0,1]$ we have $a-\one_{\{a>7/8\}}\le 8a(1-a)$.
Let $h$ be the restriction of $g$ to one fibre. Since $h$ takes values in $\{0,1\}$, Parseval gives, for $i\in U$,
\[
 \Inf_i(h)=\E\big(h(x)-h(x^{(i)})\big)^2
           =4\sum_{S\ni i}\wh h(S)^2.
\]
Thus $\frac14\sum_{i\in U}\Inf_i(h)$ counts every nonconstant squared coefficient at least once and hence bounds the variance of $h$.
Taking $a=P_Ug(y)$ above and averaging over $y$ gives
\begin{equation}\label{eq:threshold}
 \mu_g-\E B_Ug\le 8\E[P_Ug(1-P_Ug)]
       \le2\sum_{i\in U}\Inf_i(g)\le4|U|b(g)\mu_g .
\end{equation}
To control the densities of sections we shall also use the pointwise bound $B_Ug\le(8/7)P_Ug$.

\subsection{Choosing the blocks}
Fix $0<\lambda\le1$ and start with an increasing Boolean function of mean at least $\alpha/2$.
If setting some block of at most $K$ free coordinates to $1$ at least doubles the current mean, fix such a block.
Otherwise, if the current function $g$ has $b(g)>\lambda$, set a coordinate of maximum influence to $1$.
Repeat until neither operation applies.

The mean can increase by a factor of at most $2/\alpha$ in total. Since $\log(2/\alpha)\le D$, the first operation occurs at most $D/\log 2$ times.
Each step of the second kind increases the mean by a factor greater than $1+\lambda$, so there are at most $2D/\lambda$ such steps by $\log(1+\lambda)\ge\lambda/2$.
If $U$ is the set of all coordinates fixed, then
\begin{equation}\label{eq:budget}
 |U|\le D(K/\log 2+2/\lambda).
\end{equation}
At termination $b(g)\le\lambda$. Every section obtained by fixing at most $K$ of the remaining coordinates has mean at most $2\mu_g$, since the all-ones assignment maximizes the mean.

We run this procedure three times, starting afresh from $f=\one_\A$ each time.
Before the second and third runs we apply the threshold operation once to the set of all coordinates fixed in earlier runs.
In row $j$ we use $\lambda=\lambda_j$. Let $U_j$ be the set of all coordinates fixed to $1$ in that run and $g_j$ the resulting function.
We shall later remove $U_3$ from $g_2$ and $U_2\cup U_3$ from $g_1$. By \eqref{eq:threshold} we therefore want $\lambda_2|U_3|$ and $\lambda_1(|U_2|+|U_3|)$ to be small.
The last column follows from \eqref{eq:budget}.
\[
\renewcommand{\arraystretch}{1.25}
\begin{array}{cccc}
 j &\text{starting function}&\lambda_j& |U_j|\\ \hline
 1& f &D^{-13-3\sigma}&O(D^{14+3\sigma})\\
 2& B_{U_1}f &D^{-12-2\sigma}&O(D^{13+2\sigma})\\
 3& B_{U_1\cup U_2}f &D^{-1}&O(D^{12+\sigma})
\end{array}
\]
To check the starting means in the table, first note that the bound on $|U_1|$ and \eqref{eq:small} give $b|U_1|=O(D^{-\sigma})$.
By \eqref{eq:threshold} the second row therefore starts with mean at least $(1-O(D^{-\sigma}))\alpha$.
Once we have chosen $U_2$, we have $(|U_1|+|U_2|)b=O(D^{-\sigma})$, giving the same lower bound for the third row.
The mean only increases during each run, so $\mu_{g_j}\ge(1-O(D^{-\sigma}))\alpha$ for all three rows.

The powers in the table can be read from the bottom up.
Since $|U_3|=O(D^{12+\sigma})$, choosing $\lambda_2=D^{-12-2\sigma}$ keeps the relative loss for $g_2$ within $O(D^{-\sigma})$.
Applying the same rule to $|U_2|+|U_3|$ gives $\lambda_1$.

Put $V=[n]\com(U_1\cup U_2\cup U_3)$ and
\[
 F_1=B_{U_2\cup U_3}g_1,\qquad F_2=B_{U_3}g_2,\qquad F_3=g_3 .
\]
Since $\lambda_1(|U_2|+|U_3|)+\lambda_2|U_3|=O(D^{-\sigma})$ by the table,
\eqref{eq:threshold} gives $\mu_j\ge(1-O(D^{-\sigma}))\mu_{g_j}\ge\alpha/2$ for large $D$.
For $j=1,2$ let $U$ be the union of the blocks removed from $g_j$ to obtain $F_j$.
If $I\subseteq V$ and $|I|\le K$, then
\[
 \E[F_j\mid x_I=a]\le\tfrac87\E[g_j\mid x_I=a]
       \le\tfrac{16}7\mu_{g_j}\le3\mu_j .
\]
The first inequality uses $I\cap U=\emptyset$, so averaging over $U$ leaves the condition $x_I=a$ unchanged. The second follows from the stopping rule and the last from the bound on the relative loss.
For $F_3$ the stopping conditions already give \eqref{eq:local} and $b(F_3)\le D^{-1}$.

\subsection{Restoring the deleted coordinates}
For each $j$, choose $x_j\in\{0,1\}^V$ with $F_j(x_j)=1$.
On $U_j$, give row $j$ all ones and the other two rows a uniform string and its complement.
We choose the strings independently across blocks. Within each block, the two unfixed rows determine one another.
No coordinate outside $V$ can be a common $1$.

In the first row, $F_1=B_{U_2\cup U_3}g_1$ and the bits on $U_2\cup U_3$ are uniform. Thus the completed row has $f=1$ except with probability less than $1/8$.
The same bound holds for the third row, since $g_3$ was obtained by fixing $U_3$ to all ones in $B_{U_1\cup U_2}f$.

The second row requires two steps. Since $F_2=B_{U_3}g_2$, filling in $U_3$ gives $g_2=1$ except with probability less than $1/8$.
Here $g_2$ is the section of $B_{U_1}f$ with all bits on $U_2$ set to $1$.
Conditional on any successful choice on $U_3$, the bits on $U_1$ are still uniform, so the probability that $f=0$ is less than $1/8$.

By the union bound, the probability that any row fails is less than $1/8+2/8+1/8=1/2$.
Thus there is a completion with all three sets in $\A$. Their common point lies in $V$, proving Lemma~\ref{sections}.

\section{Fourier mass on a small collection of sets}\label{sec:spectrum}

We prove Lemma~\ref{spectral}. First suppose that $q=0$ and that one set $U$ of at most $K$ coordinates contains every $B\in\B$.
Applying Parseval to the conditional expectation of $v$ given $x_U$, we obtain
\[
 \sum_{S\subseteq U}\wh v(S)^2
   =\E\big[(\E[v\mid x_U])^2\big]\le3\mu^2
\]
by \eqref{eq:local}, since $\E[v\mid x_U]$ has mean $\mu$ and is at most $3\mu$.

In general the union of the sets in $\B$ may be too large for this argument.
For each $B\in\B$ we choose a small subset $T=T(B)\subseteq B$ that determines a set $U_T$ of at most $K$ coordinates containing $B$.
There may be as many as $M$ distinct choices of $T$. A random partition lets us bound their contributions together at a cost that depends on the largest $|T|$.

\subsection{Selecting a subset of each frequency}
Put $r=\lfloor K/2\rfloor$. We take $D$ large enough that $r>d\ge2$ and $r+d\le K$.
For $T\subseteq V$ let $\B(T)=\{B\in\B:T\subseteq B\}$.
Let $J(T)$ consist of the $r$ coordinates outside $T$ that occur most often in the sets in $\B(T)$, taking all available coordinates if there are fewer than $r$. Fix an order on $V$ to break ties.
Write $U_T=T\cup J(T)$.

For each $B\in\B$, start with $T=\emptyset$.
While $B\not\subseteq U_T$, adjoin to $T$ the first element $i$ of $B\com U_T$.
Choosing a coordinate outside $J(T)$ ensures that
\[
 |\B(T\cup\{i\})|\le(d/r)|\B(T)|,
\]
since each of the $r$ selected coordinates occurs at least as often as $i$ and there are at most $d|\B(T)|$ incidences in total.
As $B$ remains in $\B(T)$ throughout, the final set $T(B)$ satisfies
\begin{equation}\label{eq:label}
 T(B)\subseteq B\subseteq U_{T(B)},\qquad
 |T(B)|\le t:=\left\lfloor\frac{\log M}{\log(r/d)}\right\rfloor .
\end{equation}
Also $|T(B)|\le d$, so $|U_{T(B)}|\le K$. Let $\mathcal T$ be the collection of distinct sets $T(B)$.

\subsection{Separating the chosen coordinates}
Independently of the deletions, form $W\subseteq V$ by including each coordinate with probability $1/d$, with all choices independent.
Keller and Kindler \cite[Lemma~6, p.~10]{KK} use a related random partition to isolate one coordinate of a frequency.
Here we must isolate a prescribed subset, determined by the outcome of the deletions.
Fix $S$ with $|S|\le d$. For any realization $R=R_q(S)\in\B$, put $T=T(R)$. Since $T\subseteq S$,
\begin{equation}\label{eq:isolate}
 \PP_W(S\cap W=T)=d^{-|T|}(1-1/d)^{|S|-|T|}
                   \ge 1/(4d^t).
\end{equation}

For $T\in\mathcal T$ let
$w_T(S)=\PP(R_q(S)\in\{B\in\B:T(B)=T\})$.
This is the joint probability that the surviving set belongs to $\B$ and is assigned the subset $T$.
For this to happen every element of $S\com U_T$ must be deleted. Hence
\begin{equation}\label{eq:joint}
              w_T(S)\le q^{|S\com U_T|}.
\end{equation}
Here we use the original deletion probabilities. Conditional on the choice of $T$, the deletions need no longer be independent.
Since $W$ is independent of $R_q(S)$, \eqref{eq:isolate} gives
\[
 \PP(R_q(S)\in\B)=\sum_{T\in\mathcal T}w_T(S)
 \le 4d^t\,\E_W\sum_{\substack{T\in\mathcal T\\S\cap W=T}} w_T(S).
\]
Multiplying by $\wh v(S)^2$, summing over $|S|\le d$ and using \eqref{eq:joint}, we bound the left side of \eqref{eq:spectral} by
\begin{equation}\label{eq:reduce}
 4d^t\,\E_W\sum_{\substack{T\in\mathcal T\\T\subseteq W}}
       \sum_{\substack{|S|\le d\\ S\cap W=T}}
         q^{|S\com U_T|}\wh v(S)^2 .
\end{equation}

\subsection{Two applications of hypercontractivity}
Fix $W$ and write $x=(z,y)$, where $z$ consists of the coordinates in $W$ and $y$ of those in $V\com W$.
For $T\subseteq W$ put $c_T(y)=\E_z[v(z,y)\chi_T(z)]$.
As $T$ varies, the inner sums in \eqref{eq:reduce} involve disjoint sets of frequencies. Parseval bounds their sum by $\|v\|_2^2=\mu$, but we need a second factor of $\mu$.
The projection $\chi_T(z)c_T(y)$ retains all coefficients with $S\cap W=T$, but it may be nonzero where $v$ vanishes. Thus \eqref{eq:local} need not control the support of the projection.

Multiplying the projection by $v$ restores the support restriction.
For fixed $y$, this scales the coefficient at $T$ by $a(y)=\E_z v(z,y)$, since $\chi_T^2=1$.
To compensate, set
\[
 h_T(z,y)=v(z,y)\chi_T(z)\frac{c_T(y)}{a(y)},
\]
with value zero when $a(y)=0$. In that case $c_T(y)=0$ as well.
Thus $\E_z[h_T(z,y)\chi_T(z)]=c_T(y)$ for every $y$. Taking Fourier coefficients in $y$ gives
\begin{equation}\label{eq:match}
                \wh h_T(S)=\wh v(S)\qquad(S\cap W=T).
\end{equation}

We first use hypercontractivity to bound the sum of the squared norms of the $h_T$ with $|T|\le t$ in a single estimate.
For $a(y)>0$ we have $\E_z h_T(z,y)^2=c_T(y)^2/a(y)$ since $v$ is Boolean.
Applying \eqref{eq:hc} to $v(\cdot,y)$ with $u=1/D$ gives
\[
 \sum_{\substack{T\subseteq W\\|T|\le t}}\E_z h_T(z,y)^2
 \le \frac{D^t}{a(y)}\sum_{T\subseteq W}D^{-|T|}c_T(y)^2
 \le D^t a(y)^{(D-1)/(D+1)} .
\]
If $a(y)=0$, the final bound in the preceding display still holds since every $h_T$ vanishes on the fibre. Averaging in $y$ and using concavity, $\E_y a(y)=\mu$ and $\log(1/\mu)\le D$, we obtain
\begin{equation}\label{eq:energy}
 \sum_{\substack{T\subseteq W\\ |T|\le t}}\|h_T\|_2^2
 \le D^t\mu^{(D-1)/(D+1)}\le e^2D^t\mu.
\end{equation}

Our second use of hypercontractivity exploits the support of $h_T$ to gain another factor of $\mu$.
For $T\in\mathcal T$ with $T\subseteq W$, fix the coordinates in $U_T$.
On each such fibre the support of $h_T$ has density at most $3\mu$ by \eqref{eq:local}, since $h_T$ vanishes wherever $v$ does. This holds even when $U_T$ meets $W$.
Write $h_{T,u}$ for the function on the remaining coordinates when $x_{U_T}=u$.
For each $L\subseteq V\com U_T$ the function $u\mapsto\wh{h_{T,u}}(L)$ has Fourier coefficient $\wh h_T(J\cup L)$ at $J\subseteq U_T$.
Applying Parseval in $u$, followed by \eqref{eq:hc} and H\"older's inequality on each remaining cube, gives
\begin{align}
 \sum_{S\subseteq V}q^{|S\com U_T|}\wh h_T(S)^2
 &=\E_u\sum_{L\subseteq V\com U_T}q^{|L|}\wh{h_{T,u}}(L)^2\notag\\
 &\le \E_u\|h_{T,u}\|_{1+q}^2
 \le (3\mu)^{(1-q)/(1+q)}\|h_T\|_2^2\notag\\
 &\le 3e^{1/50}\mu\|h_T\|_2^2 .\label{eq:support}
\end{align}
The exponent of $3\mu$ in H\"older's inequality is $2/(1+q)-1$.
The last step uses $2q\log(1/\mu)\le1/50$.

Returning to \eqref{eq:reduce}, we first use \eqref{eq:match} to replace $\wh v(S)$ by $\wh h_T(S)$ and only then extend the inner sum to all $S$.
Applying \eqref{eq:support} for each $T$ and summing by \eqref{eq:energy}, we bound \eqref{eq:reduce} by
\[
 12e^{2+1/50}\mu^2(dD)^t
 \le 12e^{2+1/50}\mu^2 M^{\log(dD)/\log(r/d)}.
\]
Since $d=\lceil1000D^2\rceil$ and $r=\lfloor K/2\rfloor$, the exponent tends to $3/(9+\sigma)$.
This explains the choice $K=\lfloor D^{11+\sigma}\rfloor$. With $\sigma=0$ the limit would be $1/3$, too large for the sum in Section~\ref{sec:joint} to give a contradiction.
Fixing any $\theta$ strictly between $3/(9+\sigma)$ and $1/3$ proves Lemma~\ref{spectral} for all sufficiently large $D$, and completes the proof of Theorem~\ref{main}.

\section*{Acknowledgement}
OpenAI's ChatGPT was used in developing the proof, checking the arguments and preparing the manuscript.

\end{document}